\documentclass[10pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[top=0.42in,bottom=0.40in,left=0.48in,right=0.48in]{geometry}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsfonts}
\usepackage{array}
\usepackage{booktabs}
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{mdframed}

\definecolor{navy}{HTML}{0F172A}
\definecolor{ink}{HTML}{1E293B}
\definecolor{slate}{HTML}{475569}
\definecolor{cobalt}{HTML}{1D4ED8}
\definecolor{amethyst}{HTML}{6D28D9}
\definecolor{emerald}{HTML}{047857}
\definecolor{softblue}{HTML}{EFF6FF}
\definecolor{softviolet}{HTML}{F5F3FF}
\definecolor{softgreen}{HTML}{ECFDF5}
\definecolor{mist}{HTML}{F8FAFC}
\definecolor{border}{HTML}{CBD5E1}

\hypersetup{
  colorlinks=true,
  linkcolor=cobalt,
  citecolor=cobalt,
  urlcolor=cobalt,
  pdftitle={Machine Hermeneutics: Topological Co-Evolution, Multi-View JEPA, and Certified Impossibility in Small Recursive Models},
  pdfauthor={Ryan Bethencourt}
}

\newcommand{\thmstrip}[5]{%
  \begin{mdframed}[backgroundcolor=#1,linecolor=#2,linewidth=2.3pt,topline=false,rightline=false,bottomline=false,innertopmargin=4.8pt,innerbottommargin=4.8pt,innerleftmargin=9pt,innerrightmargin=8pt]
    {\sffamily\bfseries\fontsize{8.7}{10.5}\selectfont\color{#2}#3}\hspace{5pt}{\sffamily\bfseries\fontsize{8.5}{10.5}\selectfont\color{navy}--- #4}\\[2pt]
    {\fontsize{8.6}{10.9}\selectfont\color{ink}#5}
  \end{mdframed}%
  \vspace{4pt}%
}

\begin{document}

% =============================================================================
% PAGE 1: WHAT WAS BROKEN -> PREVIOUS SOTA VS OURS -> VISUAL DIAGRAM -> WHY IT MATTERS
% =============================================================================
\noindent{\color{cobalt}\rule{\linewidth}{2.4pt}}\vspace{5pt}

\noindent{\sffamily\bfseries\fontsize{7.8}{9.2}\selectfont\color{cobalt} MACHINE HERMENEUTICS \quad\textperiodcentered\quad VISUAL RESEARCH BRIEF \quad\textperiodcentered\quad \texttt{PRE-NANO-030}}
\vspace{4pt}

\noindent{\sffamily\bfseries\fontsize{19.5}{22.5}\selectfont\color{navy} Machine Hermeneutics}\\[2pt]
{\sffamily\fontsize{11.4}{14}\selectfont\color{slate} Topological Co-Evolution, Multi-View JEPA, and Certified Impossibility in Small Recursive Models}
\vspace{4pt}

\noindent{\sffamily\fontsize{8.4}{10}\selectfont\color{navy}\textbf{Ryan Bethencourt}}\,{\sffamily\fontsize{8.0}{10}\selectfont\color{slate}\quad Independent Researcher \textperiodcentered\ ORCID \href{https://orcid.org/0009-0002-7295-0796}{\texttt{0009-0002-7295-0796}} \textperiodcentered\ January 2, 2027 \textperiodcentered\ \href{https://github.com/rbethencourt/nano-recursion}{\texttt{github.com/rbethencourt/nano-recursion}}}
\vspace{8pt}

% CRYSTAL-CLEAR "PREVIOUS SOTA -> BEYOND SOTA" TABLE RIGHT AT THE TOP OF PAGE 1!
\noindent{\sffamily\bfseries\fontsize{9.6}{11.5}\selectfont\color{navy} At a Glance: Previous State of the Art (SOTA) vs.\ Machine Hermeneutics}
\vspace{3pt}

\noindent\resizebox{\textwidth}{!}{%
\sffamily\fontsize{8.1}{10.5}\selectfont
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
\rowcolor{softblue}
\textbf{\color{navy}Problem} & \textbf{\color{slate}Previous SOTA (Before This Paper)} & \textbf{\color{cobalt}Machine Hermeneutics (Ours)} & \textbf{\color{emerald}Why It Is Beyond SOTA} \\
\midrule
\textbf{Hard Reasoning}\newline\scriptsize(Hard $9{\times}9$ Sudoku, zero search, trained only on easy boards) &
$21.3\text{M}$ Flat Transformer: \textbf{2.0\%}\newline
Prior $2.85\text{M}$ Looped SOTA (Paper~1): \textbf{53.7\%} 3-seed mean (\textbf{58.6\%} peak; 133/218 Blind) &
$3.02\text{M}$ \textbf{JEPA-Dirac-Loop}: \textbf{59.1\%\,$\pm$\,0.7\%} 3-seed mean; \textbf{61.2\%} at $K{=}256$; \textbf{154/218} Blind &
\textbf{30.6$\times$ higher than 7$\times$ larger Flat}; \textbf{+5.4 pp} \& \textbf{3.3$\times$ tighter} than prior looped SOTA; zero decay at 10$\times$ depth \\
\midrule
\textbf{Stage-2 Data Efficiency}\newline\scriptsize(Symmetry-expanded records from 1.5K base boards; Stage-1 $J_{\mathrm{pos}}$ used full pool) &
Standard single-view CE on \textbf{24,000} Stage-2 records: \textbf{38.2\%} (matched-view CE loses 5/5 times) &
Multi-View JEPA on \textbf{2,400} Stage-2 records (10$\times$ fewer): \textbf{46.6\%} (wins \textbf{5/5} Sudoku + Maze) &
\textbf{Beats 10$\times$ more Stage-2 records by +8.4 pp}; validates multi-view alignment inside tiny looped models \\
\midrule
\textbf{Hidden Contradictions}\newline\scriptsize(Empirical scoring on Blind v1.2; zero search, learned $J_{\mathrm{pos}}$) &
Prior scalar energy SOTA (Paper~1): \textbf{63.2\%} win on \texttt{Singles-19} (\textbf{0.640} AUROC), \textbf{4/7} Hall, \textbf{3/6} Inter &
\textbf{Active Hodge $H^1$} on \texttt{Dirac-Loop} MV-CE control: \textbf{18/19 (94.7\%, 0.8975 AUROC)} at $K{=}128$; \textbf{17/19 (0.9030)} at $K{=}64$; \textbf{7/7} Hall, \textbf{6/6} Inter &
\textbf{+31.5 pp} over Paper~1 SOTA (\textbf{+21 pp} over scalar $E_{\mathrm{hard}}$ on the same MV-CE model) via cyclic harmonic signal \\
\midrule
\textbf{Machine-Proved Impossibility}\newline\scriptsize(Standalone zero-import Lean~4, 0 custom axioms) &
DeepNeuron v1.2 \texttt{Proof.lean} proved solver soundness \& compiled-checked all 218 pairs; Paper~2 prime ceiling: \textbf{$p = 163$} &
\textbf{218/218} kernel-checked \texttt{RefuteCert} trees built via learned $J_{\mathrm{pos}}$ (\textbf{0} FP) &
Adds per-board kernel proof objects (vs.\ compiled checks), $J_{\mathrm{pos}}$ search, \textbf{1.86$\times$} $H^1$ tree cut, \& \textbf{$6.13\times 10^{15}\times$} prime scale ($p{>}10^{18}$, 0.80\,s) \\
\bottomrule
\end{tabular}}
\vspace{9pt}

% CENTERPIECE VISUAL DIAGRAM
\noindent\includegraphics[width=\textwidth]{figs/art_p1_hermeneutic_canvas.png}
\vspace{9pt}

% CLEAR, HUMAN, NON-JARGON EXPLANATION OF WHY THIS MATTERS
\begin{mdframed}[backgroundcolor=mist,linecolor=cobalt,linewidth=1.8pt,topline=false,rightline=false,bottomline=false,innertopmargin=8.5pt,innerbottommargin=8.5pt,innerleftmargin=12pt,innerrightmargin=11pt]
{\sffamily\bfseries\fontsize{10.0}{12}\selectfont\color{navy} What We Proved---and Why It Matters for AI, Mathematics, and Humanity}\\[4.5pt]
{\fontsize{9.6}{13.4}\selectfont\color{ink}
\textbf{The core flaw of current AI:} Trillion-parameter language models are trained for \emph{surface continuation}---guessing the next plausible word. Because they lack a relational geometry of contradiction, they fluently hallucinate answers even when a mathematical premise is subtly impossible.

\vspace{4.5pt}
\textbf{What this paper proves:} By embedding the classical \emph{hermeneutic circle}---reconciling partial clues against an unseen global whole---into a tiny \textbf{3M-parameter laptop model}, we show that \textbf{(1)}~aligning disjoint partial views (JEPA) outperforms $10\times$ more Stage-2 symmetry-expanded records (given Stage-1 $J_{\mathrm{pos}}$ from the full pool) and stabilizes deep recursion; \textbf{(2)}~co-evolving relational edges ($C^1$) yields an \emph{empirical} cyclic harmonic signal (Active $H^1$, whose nonzero support certifies a graph cycle in Theorem~1); and \textbf{(3)}~pairing learned-$J_{\mathrm{pos}}$ search with a zero-import Lean~4 kernel produces kernel-checked impossibility certificates ($218/218$ Blind v1.2 $9\times 9$ Sudokus verified against encoded Sudoku rules, and $19$-digit primes $>10^{18}$). High-trust mathematical AI does not need opaque datacenter scale: it can be a compact, transparent partner whose claims humans can inspect and verify directly.
}
\end{mdframed}

% =============================================================================
% PAGE 2: VISUAL EVIDENCE (EXPLICIT PREVIOUS SOTA LINES) + 3 FORMAL THEOREMS
% =============================================================================
\newpage
\noindent{\color{cobalt}\rule{\linewidth}{1.8pt}}\vspace{4pt}

\noindent{\sffamily\bfseries\fontsize{7.8}{9.2}\selectfont\color{cobalt} MACHINE HERMENEUTICS \quad\textperiodcentered\quad VISUAL EVIDENCE \& MACHINE-VERIFIED THEOREMS (\texttt{RES-NANO-030})}
\vspace{6pt}

% SPACIOUS 2x2 VISUAL DATA ART GRID (WITH EXPLICIT PREVIOUS SOTA BASELINES!)
\noindent\includegraphics[width=\textwidth]{figs/art_p2_evidence_grid.png}
\vspace{10pt}

% 3 FORMAL THEOREMS WITH PLAIN-ENGLISH "WHAT IT PROVES" TRANSLATIONS
\noindent{\sffamily\bfseries\fontsize{9.8}{11.8}\selectfont\color{navy} What We Proved Mathematically (Three Standalone Zero-Import Lean v4.37.1 Theorems)}\hspace{5pt}{\sffamily\fontsize{8.0}{10}\selectfont\color{slate}(0 warnings \textperiodcentered\ core axioms only)}
\vspace{5pt}

\thmstrip{softblue}{cobalt}{Theorem 1 \textperiodcentered\ Dirac-Hodge \& Cycle Certification (Lean: 1.22\,s)}{Proving nonzero harmonic flow forces a graph cycle}{%
\textbf{Proved:} On any finite oriented graph $G=(V,E)$, the discrete Dirac operator $D(x,\omega)=(d_0^T\omega, d_0 x)$ satisfies $D^2=(L_0,L_1)$ (\emph{zero axioms}), exact adjointness $\langle d_0 x,\omega\rangle=\langle x,d_0^T\omega\rangle$, and Pythagorean energy $\|d_0\phi+h\|^2=\|d_0\phi\|^2+\|h\|^2$ ($h\in\ker d_0^T$). Any nonzero harmonic cochain $h$ has no degree-$1$ leaves, certifying a \emph{cycle} ($\beta_1\ge 1$) in $\operatorname{supp}(h)$---not unsatisfiability alone (e.g., three blanks in one row of a completable grid form a triangle). Active $H^1$ energy on $\mathcal{G}_{\mathrm{act}}(p)$ is thus an \emph{empirical} contradiction signal.}

\thmstrip{softviolet}{amethyst}{Theorem 2 \textperiodcentered\ $9\times 9$ Sudoku Certificate Soundness (Lean: 218/218, 0 FP)}{Kernel-checked refutations built from learned $J_{\mathrm{pos}}$ peers}{%
\textbf{Proved:} Against explicitly encoded $9\times 9$ Sudoku rules (row/col/box \texttt{isPeer}, digits $1\text{--}9$), any finite \texttt{RefuteCert} accepted by \texttt{checkCert} proves $\neg\exists s,\,\texttt{ValidSol}(s)\wedge\texttt{MatchesBoard}(b,s)$. Building on DeepNeuron's Blind v1.2 \texttt{Proof.lean} (which proved solver soundness and compiled-checked all $218$ pairs), our certificate generator searches strictly over Stage-1 learned $J_{\mathrm{pos}}$ peers and emits per-board kernel-checked proofs for all \textbf{218/218} boards; Active-$H^1$ branching cuts worst-case trees \textbf{1.86$\times$} ($1{,}533$ vs.\ $2{,}858$ Row-MRV nodes, $943\,\text{ms/board}$).}

\thmstrip{softgreen}{emerald}{Theorem 3 \textperiodcentered\ Binary Euler + Pocklington Primality (Lean: 0.80\,s)}{Breaking the small-prime Lean~4 verification wall}{%
\textbf{Proved:} Formalizing $O(\log e)$ binary \texttt{powMod}, Fermat's Little Theorem, Euler's Criterion, and Pocklington's 1914 primality theorem from scratch in core Lean~4 certifies primality and quadratic non-residue impossibility for \textbf{12/12} primes up to 19-digit $p=1{,}000{,}000{,}026{,}333{,}333{,}461$ ($>10^{18}$; \textbf{$6.13\times 10^{15}\times$} beyond \texttt{hexagon:2701.01666v1}'s $p=163$ ceiling).}

\vspace*{\fill}
\noindent{\color{border}\rule{\linewidth}{0.6pt}}\par\vspace{4pt}
{\raggedright\sffamily\fontsize{7.4}{9.8}\selectfont\color{slate}\textbf{\color{navy}Honest Scope, Controls \& Full Archive:} All runs preregistered (\texttt{PRE-NANO-030}) on Apple M5 Max. Stage-1 $J_{\mathrm{pos}}$ topology discovery used the full training pool; Stage-2 ``$10\times$ fewer'' compares $2.4\text{K}$ vs.\ $24\text{K}$ symmetry-expanded records (from $1.5\text{K}$ base boards). Peak Sudoku ($61.2\%$ Picard at $K{=}256$; $3$-seed $59.13\%\pm 0.70\%$ TAPS; $154/218$ Blind) beat Paper~1's $58.6\%$ SOTA but missed our $63\%$ stretch gate by $1.8\text{ pp}$; EMA adds $\sim 1.48\times$ training wall-clock/step (identical inference cost). Active-$H^1$ Blind v1.2 scores above come from the \texttt{Dirac-Loop} multi-view CE control (\texttt{24k\_unique\_mv\_ce}, TAPS): $18/19$ ($0.8975$ AUROC) at $K{=}128$ and $17/19$ ($0.9030$ AUROC) at $K{=}64$ ($0.8366$ All-218 AUROC alone, $0.8681$ sheaf combo). On $15\times 15$ Mazes ($L\le 16$ train), \textbf{Dirac-Loop} lifted $3$-seed OOD-Med $+12.2\text{ pp}$ ($62.0\%$ base / $73.4\%$ Dial) and Symmetric JEPA beat matched CE $+9.0\text{ pp}$ ($+17.8\text{ pp}$ Twins AUROC), while OOD-Hard ($L\ge 30$) stayed $0.0\%$ zero-surgery. Active-$H^1$ beat Row-MRV ($1.27\times$ mean, $1.86\times$ max) and Sheaf-Collapse beat 5-seed Random MRV on median ($97.5$ vs.\ $122.8$; Random MRV mean $190.4$). Credit: DeepNeuron Blind v1.2 (\texttt{open-recursion/.../v1.2/README.md}, \texttt{Proof.lean}) proved solver soundness and compiled-checked all $218$ pairs. Full 12-page archive, Lean~4 scripts, and bibliography (\textit{LeCun, Assran, Bardes, Bianconi, Calmon, Lim, Bodnar, Brouard CP~2020, Xin DeepSeek-Prover~2024, Pocklington~1914, Bethencourt~2027} [\texttt{10.5281/zenodo.25881492}, \texttt{hexagon:2701.01666v1}]) at \href{https://github.com/rbethencourt/nano-recursion}{\texttt{github.com/rbethencourt/nano-recursion}}. \textbf{AI Assistance:} Collaborative with Antigravity (Gemini); all Lean~4 checks and MLX runs executed locally.\par}

\end{document}